\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{016}
\newcommand{\PLversion}{1.0.5}
\usepackage{booktabs}

\newif\ifcirctikz
\IfFileExists{tikz.sty}{\circtikztrue\usepackage{tikz}}{}
\usepackage{xcolor}
\ifdefined\stockheight\stockheight=\paperheight\stockwidth=\paperwidth\fi
\definecolor{plteal}{RGB}{24,91,97}
\definecolor{plred}{RGB}{170,57,38}
\definecolor{plgray}{RGB}{93,115,121}
\definecolor{plpale}{RGB}{224,239,239}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\hypersetup{pdftitle={The Gap-Vertex Number of Generalized Petersen Graphs},pdfauthor={Troy Valiyaparampil},
  pdfsubject={The exact gap-vertex number of every generalized Petersen graph, via circulant colourings and cyclic word insertion.},
  pdfkeywords={graph labelling, generalized Petersen graph, circulant colouring, vertex-gap number, MSC 05C78, 05C15}}
\newcommand{\vg}{\chi_v^g}
\title{The Gap-Vertex Number of\\Generalized Petersen Graphs}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\makeatletter
\long\def\@makecaption#1#2{\par\smallskip\noindent
  \parbox{\linewidth}{\normalfont\small\textbf{#1.} #2}\par\smallskip}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
For $1\le k<n/2$, we determine the least $h$ such that integer labels from $0$ to $h-1$ on $P(n,k)$ give adjacent vertices distinct gaps. A vertex's gap is the largest minus the smallest label among its neighbours. The minimum is four for $P(3,1)$ and $P(6,2)$, two for even $n$ and odd $k$, and three otherwise. This proves Conjecture~4.1 of Sundarrajan and Murugan. We transfer circulant three-colourings with jumps $1,k,3k$ or $1,k,3$ to gap labellings. Modular multipliers, insertion and finite certificates complete the construction. Lean~4 verifies the classification.
\end{abstract}
\PLsubjects{graph labelling, generalized Petersen graph, circulant colouring, vertex-gap number}{05C78, 05C15}

\section{The classification}
Let $1\le k<n/2$. Write $u_i,v_i$ for the outer and inner vertices of $P(n,k)$, indexed modulo $n$. Its edges are $u_i u_{i+1}$, $u_i v_i$ and $v_i v_{i+k}$. For labels in $\{0,\ldots,h-1\}$, a vertex with neighbour labels $x,y,z$ has gap $D(x,y,z)=\max(x,y,z)-\min(x,y,z)$. A gap labelling requires adjacent vertices to have distinct gaps. Write $\vg$ for the least admissible $h$. Adding one to every label gives the positive-label convention in~\cite{sm}.
For the outer and inner label rows $(a,b)$ write the two rows of gaps as
\[
 U_i=D(a_{i-1},a_{i+1},b_i),\qquad V_i=D(b_{i-k},b_{i+k},a_i).
\]
The edge tests are $U_i\ne U_{i+1}$, $U_i\ne V_i$ and $V_i\ne V_{i+k}$ for every $i$.

\begin{theorem}\label{main}
For every admissible pair $(n,k)$,
\[
\vg(P(n,k))=
\begin{cases}
4 & (n,k)=(3,1)\text{ or }(6,2),\\
2 & n\text{ even and }k\text{ odd},\\
3 & \text{otherwise}.
\end{cases}
\]
\end{theorem}

\paragraph{Related work.} Sundarrajan and Murugan proved the first two branches and several infinite families of the third~\cite[Theorems 3.1 and 3.3--3.8, Corollary 3.2 and Proposition 3.9]{sm}. They proposed the displayed classification as Conjecture~4.1. Earlier Project Lemma constructions treat odd steps in specified ranges and all orders at step four~\cite{odd,four}. The result proved here supplies a uniform upper bound for the whole remaining branch.

The lower bound follows directly. With at most two labels, every gap is zero or one. If $n$ is odd the outer cycle prevents these gaps from colouring the graph. If $k$ is even, use the odd cycle $u_0,u_1,\ldots,u_k,v_k,v_0,u_0$. In the bipartite case, label $u_i$ by $i\bmod 2$ and every $v_i$ by one. The gaps on the two layers are respectively $i\bmod2$ and $1-(i\bmod2)$. A single label makes all gaps zero. The four-label cases and their three-label exclusions are given in~\cite[Proposition 3.9]{sm}.

\newpage
\section{Transferring a circulant colouring}
A word $c:\mathbb Z/n\mathbb Z\to\{0,1,2\}$ separates a jump $d$ if $c_i\ne c_{i+d}$ for every $i$.
\begin{lemma}\label{transfer}
If $c$ separates $1,k,3k$, there is a three-label gap labelling with every outer label zero. If it separates $1,k,3$, there is one with every inner label zero.
\end{lemma}
\begin{proof}
In the first case label $v_i$ by $c_i$. The outer gap is $c_i$, and the inner gap is $\max(c_{i-k},c_{i+k})$. Jump one handles the outer edges. Jump $k$ rules out equality across a spoke. For an inner edge the two maxima come from index sets $\{i-k,i+k\}$ and $\{i,i+2k\}$. Every cross difference is $\pm k$ or $\pm3k$, so equality is impossible. In the second case label $u_i$ by $c_i$. The inner gap is $c_i$ and the outer gap is $\max(c_{i-1},c_{i+1})$. Across an outer edge the cross differences are $\pm1$ or $\pm3$. The remaining edges use jumps one and $k$.
\end{proof}

Write $[a]_n$ for the least residue. Call $a$ separated if $n/3\le[a]_n\le2n/3$. For any integer $q$ set
\[
 c_i=\lfloor 3qi/n\rfloor\bmod3.
\]
This is periodic modulo $n$. If $qd$ is separated, adding $d$ increases the floor by one or two modulo three, including at the two closed endpoints. Thus $c$ separates $d$. This elementary character construction is part of the ordinary circulant colouring method. For the finite abelian criterion see Gal\'an~\cite[Theorem W]{characters}. We use only the sufficient direction just proved.

Let $I=[n/3,2n/3]$ and $J=[4n/9,5n/9]$. If $x\in J$, then $x$ and $3x-n$ lie in $I$. By Lemma~\ref{transfer}, either of the following conditions on an integer $q$ suffices:
\[
  [q]_n\in I,\ [kq]_n\in J \quad\text{(outer zero)},\qquad
  [q]_n\in J,\ [kq]_n\in I \quad\text{(inner zero)}.
\]
In Figure~\ref{fig:transfer-example}, $13\in J$ puts both $13$ and $3\cdot13-29=10$ in $I$.
The remaining test is $[8\cdot13]_{29}=17\in I$.

\begin{figure}[!ht]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(428,134)
\ifcirctikz
  \put(0,0){\begin{tikzpicture}[x=1pt,y=1pt]
    \path[use as bounding box] (0,0) rectangle (130,134);
    \begin{scope}[shift={(65,70)}]
      \draw[plgray,thin] (0,0) circle[radius=43pt];
      \foreach \j in {0,...,28}
        \draw[plgray,thin] ({90-360*\j/29}:43pt)--({90-360*\j/29}:46pt);
      \draw[plteal,line width=3.6pt] (-30:43pt) arc(-30:-150:43pt);
      \draw[plred,line width=3.6pt] (-70:35pt) arc(-70:-110:35pt);
    \end{scope}
  \end{tikzpicture}}
\else
  {\color{plgray}\linethickness{.5pt}
  \qbezier(102.24,48.5)(114.65,70)(102.24,91.5)
  \qbezier(102.24,91.5)(89.83,113)(65,113)
  \qbezier(65,113)(40.17,113)(27.76,91.5)
  \qbezier(27.76,91.5)(15.35,70)(27.76,48.5)}
  {\color{plteal}\linethickness{3pt}
  \qbezier(27.76,48.5)(40.17,27)(65,27)
  \qbezier(65,27)(89.83,27)(102.24,48.5)}
  {\color{plred}\linethickness{3pt}
  \qbezier(53.03,37.11)(65,32.75)(76.97,37.11)}
\fi
\newcommand{\tagat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\residue}[2]{\put(#1,#2){\color{white}\circle*{8}}\put(#1,#2){\circle*{5}}}
\residue{100.59}{45.87}\residue{78.73}{29.25}\residue{42.83}{33.16}
\tagat{65}{124}{$0$}\tagat{112}{39}{$10$}\tagat{84}{15}{$13$}\tagat{35}{20}{$17$}
\tagat{65}{74}{$\mathbb Z/29\mathbb Z$}
\tagat{65}{58}{\footnotesize clockwise}
\put(151,111){\color{plteal}\rule{17pt}{3.5pt}}
\put(176,110){$I=[n/3,2n/3]$}
\put(151,92){\color{plred}\rule{17pt}{3.5pt}}
\put(176,91){$J=[4n/9,5n/9]$}
\put(151,63){$d$}\put(200,63){$[13d]_{29}$}\put(274,63){Use in the proof}
\put(151,57){\color{plgray}\rule{248pt}{.4pt}}
\put(151,43){$1$}\put(209,43){$13\in J$}\put(274,43){Spoke and outer edges}
\put(151,27){$8$}\put(209,27){$17\in I$}\put(274,27){Inner edges}
\put(151,11){$3$}\put(209,11){$10\in I$}\put(274,11){Outer gap comparisons}
\end{picture}
\par\smallskip
$u_1:\ D(0,2,0)=2\qquad u_0:\ D(1,1,0)=1\qquad
 v_0:\ D(0,0,0)=0\qquad v_8:\ D(0,0,1)=1$
\caption{The multiplier $q=13$ on $P(29,8)$. The outer arc is $I$ and the inner arc is $J$.
With all inner labels zero, the outer labels at $28,0,1,2,8$ are $1,0,1,2,1$.
The gaps along $u_1,u_0,v_0,v_8$ differ across all three kinds of edge.}
\label{fig:transfer-example}
\end{figure}

\clearpage
\section{Choosing the multiplier}
Table~\ref{tab:proof-roadmap} gives the first applicable argument. Writing $q=(n+r)/2$, we have $q\in J$ exactly when $|r|\le n/9$. For even $k$ and $n\ge3k$
the bound $r\le4n/(3k)$ fits this interval when $k\ge12$. Near the diagonal,
rounding $r$ in one class modulo four costs less than four. For $s=n-2k\ge5$,
$n/(3s)+4\le n/9$ requires $n\ge36s/(s-3)$, whose right side decreases from $90$ at $s=5$.

\begin{table}[!ht]
\centering
\begin{tabular}{@{}p{.35\linewidth}p{.60\linewidth}@{}}
\toprule
Parameter regime & Argument\\
\midrule
$(3,1)$, $(6,2)$, or even $n$ with odd $k$ &
Known four-label exceptions and bipartite two-label cases.\\
\addlinespace[2pt]
$k=2$ or $n=2k+1$ &
At step two, four seeds extend by insertion; seven finite word certificates
cover smaller orders in their residue classes. The diagonal reduces to step two.\\
\addlinespace[2pt]
$n\ge90$, $k\ge12$ &
General multiplier choices for $n\ge3k$ and for even or odd $n$ with $2k<n<3k$.\\
\addlinespace[2pt]
$n\ge90$, $k<12$ &
Small-step multipliers for odd steps and for $k=4,6,8,10$.\\
\addlinespace[2pt]
$n<90$ &
Of the 1,324 remaining pairs, 1,282 pass a bounded multiplier search.
The other 42 use finite word certificates.\\
\bottomrule
\end{tabular}
\caption{Proof of Theorem~\ref{main} by parameter regime.}
\label{tab:proof-roadmap}
\end{table}

First suppose $n\ge90$, $k\ge12$ and $n\ne2k+1$.

\paragraph{Orders $n\ge3k$.}
For odd $k$ choose $q=\lfloor n/2\rfloor$. This belongs to $J$. The residue $[kq]_n$ is $n/2$ for even $n$ and $(n-k)/2$ for odd $n$, both in $I$. For even $k$ choose $q=\lceil n/2+n/(3k)\rceil$ and set $r=2q-n$. Then
\[
 2n/(3k)\le r < 2n/(3k)+2 \le 4n/(3k).
\]
Consequently $0\le r\le n/9$ and $[kq]_n=kr/2\in I$. Thus $q\in J$.

\paragraph{Even $n$ with $2k<n<3k$.}
Take $q=n/2$ for odd $k$ and $q=n/2+1$ for even $k$. In both cases $q\in J$. The respective residues $[kq]_n$ are $n/2$ and $k$, both in $I$.

\paragraph{Odd $n$ with $2k<n<3k$.}
Put $s=n-2k$. For $s=3$, take $m=\lceil n/6\rceil$ and $q=2m$. We have $n/6\le m<n/6+1$, giving $q\in I$ and $[kq]_n=n-3m\in J$, since $n\ge90$. This uses the outer-zero condition.

For odd $s\ge5$, seek $q=(n+r)/2$ with $r$ odd. Since $4kq=(2k+r)n-sr$, imposing $2k+r\equiv3\pmod4$ gives
\[
  kq-un=(3n-sr)/4,\qquad u=(2k+r-3)/4.
\]
This lies in $I$ exactly when $n\le3sr\le5n$. Take the least $r\ge n/(3s)$ in that residue class. Then $n\le3sr<n+12s<5n$, as $3s<n$. Also $36s/(s-3)\le90\le n$, so $r<n/(3s)+4\le n/9$. Hence $q\in J$, proving the inner-zero condition. Only $s=1$ remains in this range.

\paragraph{Steps below twelve.}
For $n\ge90$ and $1\le k<12$, an odd $k$ works with $q=\lfloor n/2\rfloor$, as $3k\le n$. For $k=4,6,8,10$, choose the nearest integer to $(k-1)n/(2k)$, rounding a tie upwards. The residue $[kq]_n$ differs from $n/2$ by at most $k/2\le n/18$. Also $q\in I$, since $k\ge4$ and $n\ge90$. The remaining step is two.

\section{Step two, the diagonal and the finite range}
At step two the edge tests use seven consecutive columns. If the first six columns of a cyclic word of length $b\ge10$ recur at index four, prepend the first four columns. Every seven-column window already occurred and the prefix condition persists~\cite[Lemma 2, $W=6$, $d=4$]{four}. The seeds in Table~\ref{seeds} pass the edge tests and cover all four residues modulo four.
\begin{table}[ht]\small
\centering
\begin{tabular}{rll}
\toprule
$b$ & Outer labels & Inner labels\\
\midrule
12 & \texttt{121012101210} & \texttt{021202120212}\\
13 & \texttt{2201220122121} & \texttt{2022202220222}\\
18 & \texttt{011201120110101111} & \texttt{122212221201112011}\\
15 & \texttt{102210221022202} & \texttt{222222222211221}\\
\bottomrule
\end{tabular}
\caption{The four repeatable step-two words.}\label{seeds}
\end{table}

Below the seeds, seven further words for $5,7,8,9,10,11,14$ complete the nonexceptional orders.
At $n=2k+1$, the map $u_i\mapsto v_{2i}$, $v_i\mapsto u_{2i}$ gives an isomorphism onto $P(n,2)$ for $k\ge2$, since $2k\equiv-1\bmod n$ and doubling is invertible. The remaining diagonal pair $(3,1)$ is the known exception.

For $3\le n<90$, omitting step two, the diagonal and the bipartite cases leaves 1,324 pairs. Testing $0\le q<n$ gives a multiplier for 1,282. For the other 42, the supplied rows pass all three edge tests of Section~1. This completes the proof of Theorem~\ref{main}.

\paragraph{Concluding remarks.}
One separated triple of jumps controls all three edge types. The 42 direct labellings show that a three-label solution can exist even when no multiplier works.

\paragraph{Verification.}
Lean 4.36.0 checks Theorem~\ref{main}, including the two exceptional lower bounds, the finite partition and the packed ternary words. The proof and certificates are unchanged from \href{https://github.com/troytsv/project-lemma/releases/tag/petersen-gap-conjecture-v1.0.1}{version 1.0.1}. Historical priority beyond the cited sources remains undetermined. The archive below includes 53 words in \mbox{\texttt{checks/words.json}}. Run \mbox{\texttt{python checks/verify.py}} to check them.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/petersen-gap-conjecture-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation and requested a stronger result. AI systems in OpenAI Codex developed the circulant transfer and multiplier constructions, found the finite labellings, wrote the checker and the Lean proofs, and drafted the paper.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}